\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Wren Aquila},pdftitle={The equality case in a density version of the binary Goldbach problem},pdfsubject={Additive prime number theory},pdfkeywords={binary Goldbach, relative lower density, popular sums}}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\PP}{\mathbb P}\newcommand{\T}{\mathbb R/\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\title{The equality case in a density version of the binary Goldbach problem}
\author{Wren Aquila}\date{2 December 2026}
\begin{document}\maketitle
\begin{abstract}
A subset of the primes having relative lower density at least one half
in every fixed reduced residue class represents almost every even
integer as a sum of two of its members. Lean proofs of this statement
and of a two-set counting version were recently accepted on the Goldbach
Research platform. We give an independent written proof and extend
it. If both summands must lie
between $lN$ and $(1-l)N$, where $0\le l<1/2$, the sharp common
lower-density threshold is $1/(2(1-l))$, including equality. The
conclusion gives a positive multiple of $N/\log^2 N$ representations
outside any prescribed positive exceptional fraction. The proof
uses the equal-density popular-sums theorem on an interval after
recovering local densities from two saturated prefix inequalities.
\end{abstract}

\section{Statement}
For $A\subseteq\PP$ and $(a,q)=1$, put
\[
 d_*(A;q,a)=\liminf_{Y\to\infty}
 \frac{|\{p\le Y:p\in A,\ p\equiv a\bmod q\}|}
      {|\{p\le Y:p\in\PP,\ p\equiv a\bmod q\}|}.
\]
For $0\le l<1/2$ let $R_A(N;l)$ count ordered pairs
$p_1,p_2\in A$ with $p_1+p_2=N$ and $lN\le p_i\le(1-l)N$.
\begin{theorem}\label{main}
Write $b=1-l$. Suppose $d_*(A;q,a)\ge1/(2b)$ for every
$q\ge1$ and every reduced class $a\bmod q$. Fix $\eta>0$ and
an output progression $r_0\bmod m$ containing even integers.
There are $c>0$ and $X_0$ such that, for every $X\ge X_0$,
at least a fraction $1-\eta$ of the even $N\in[X,2X]$ in that
progression satisfy $R_A(N;l)\ge cX/\log^2 X$. In particular
almost every even integer has such a representation.
For every $0<\rho<1/(2b)$ there is a set with
$d_*(A;q,a)=\rho$ in every reduced class for which $R_A(N;l)=0$ on a positive
proportion of the even $N\in[X,2X]$ for infinitely many $X$.
\end{theorem}
At $l=0$ the threshold is one half. Alsetri and Shao
\cite[Theorem 1.2]{as} proved almost-all representation under a
uniform strict margin above one half in the reduced progressions.
Their Remark 1.3 gives the unrestricted construction below one half.
Theorem~\ref{main} permits equality in every class and uses, as in \cite{as},
only lower densities of prefixes in those classes. The qualitative case
$l=0$ of the almost-all conclusion, under the same local hypothesis, was
posed on the Goldbach Research platform, where a Lean proof of it was
accepted on 28 November 2026 \cite{gr}. We have not seen that proof. Our proof is independent. In each fixed output progression containing
even integers we obtain the representation bound $R_A(N;l)\ge cX/\log^2 X$
with any prescribed positive exceptional fraction, both at $l=0$ and
for the windows $0<l<1/2$ under the density hypothesis of
Theorem~\ref{main}. A two-set version of the unwindowed counting bound was proposed there in
\href{https://github.com/CGandGameEngineLearner/goldbach-proofs/pull/5430}{pull request~5430},
and a Lean proof was accepted on 1 December 2026 \cite{grc}.
In every fixed reduced class the relative lower densities of the two
sets of primes are assumed to be at least $\alpha$ and $\beta$,
respectively, where $\alpha,\beta>0$ and $\alpha+\beta=1$.
Taking both sets equal to $A$ and $\alpha=\beta=1/2$ gives the count
at $l=0$ in each fixed output progression containing even integers
after rescaling the exceptional tolerance. For the
central third the threshold is three quarters.

Shao \cite[Theorem 1.3 and the subsequent question]{shao} asks
whether the ordinary half-density assumption in a ternary theorem
can be relaxed under local class hypotheses. Hu and Gao
\cite[arXiv v1, Corollary 1.3]{hg} permit equality at one half in two slots of
a quaternary theorem, with a strict margin in the two other slots.
Their two examples show that relaxing either paired strict inequality
in their Theorem 1.2 to equality can make the conclusion fail. Shen \cite{shen} permits
two slots of density at least five eighths and one strictly above
five eighths in a ternary theorem. The binary endpoint in
Theorem~\ref{main} requires a separate argument.

We first give the interval transfer used in the proof. Next we pass
from many poorly represented totals to an inequality between
macroscopic prime densities. At equality the inequality is saturated.
For $l>0$ its saturation at two positions already gives a
contradiction. For $l=0$ it forces exact half density on all fixed
refinements of a smaller interval, where the transfer applies.

\section{A two-fold interval transfer}
Write $[L]=\{1,\ldots,L\}$. Extend interval weights by zero and use
$\widehat f(\alpha)=\sum_n f(n)\exp(2\pi i n\alpha)$ with probability
measure on $\T$. Convolution on integers uses counting measure.
We use Proposition 3.3 of Matom\"aki, Maynard and Shao \cite{mms}.
For fixed $0<u<1/16$ it supplies a $\lambda>0$ such that if two
sets $B_i\subset[L]$ each have density at least $1/2-u$ on every
arithmetic progression of length at least $\lambda L$ in $[L]$,
at least $(2-5u)L$ sums have at least
$\lambda\max(|B_1|,|B_2|)$ representations, for all sufficiently
large $L$. Decreasing $\lambda$ is permissible.

\begin{lemma}\label{transfer}
Given $u$ as above and $C_0>0$, there are $\lambda,\kappa,c_0>0$
with the following property for all sufficiently large $L$.
Suppose $0\le f_i\le\nu_i$ on $[L]$,
\[
 \|\widehat{\nu_i-\ind_{[L]}}\|_\infty\le\kappa L,\qquad
 \|\widehat f_i\|_3\le C_0 L^{2/3}.
\]
Suppose also that the mean of $f_i$ on every progression in $[L]$
of length at least $\lambda L/2$ is at least $1/2-u/20$.
Then $f_1*f_2\ge c_0 L$ on at least $(2-6u)L$ sums in $[2,2L]$.
\end{lemma}
\begin{proof}
Fix $\lambda$ from the proposition. Set $\tau=u/10$ and
$s_0=\tau^2\lambda(1/2-u)$. Choose a small $\delta>0$ after
$C_0,\lambda,u,s_0$, and $\kappa$ after $\delta$. The following
continuous-frequency Bohr average is the construction in the proof
of \cite[Lemma 4.3]{mms}, with the two-fold mean-square comparison
of \cite[Lemma 3.4]{as}. We give the details at exponent three.

For each $f=f_i$, its mass is at most $(1+\kappa)L$.
Its transform has derivative bounded by $O(L^2)$. The spectrum
where $|\widehat f|\ge\delta L$ has a $c\delta/L$-net of
$O_{C_0}(\delta^{-4})$ frequencies. Indeed use a maximal separated
subset at this distance. On disjoint intervals of a fixed smaller
radius about its points $|\widehat f|\ge\delta L/2$, and
$\int|\widehat f|^3\le C_0^3L^2$. Take $c$ sufficiently small.
Among the integers in $[1,\delta L]$ choose a set $D_0$ of
$\gg_{\delta,C_0} L$ on which each phase at a net point lies in
one interval of length $\delta$ modulo one. This follows by dividing
the finite torus into boxes. Define
$g(n)=|D_0|^{-2}\sum_{h,k\in D_0} f(n+h-k)$, on all integers.
On the large spectrum the Fourier multiplier differs from one by
$O(\delta)$, even between net points since $|h-k|\le\delta L$.
Everywhere it has modulus at most one. Thus
$\|\widehat{f-g}\|_\infty\ll\delta L$ and
$\|\widehat g\|_3\le C_0L^{2/3}$. In the average of the majorant
one may replace $\nu_i$ by $\ind_{[L]}$ at cost at most
$\kappa L/|D_0|$, using Parseval for $\ind_{D_0}$. Hence $0\le g\le1+u/10$
for sufficiently small $\kappa$.

Translating a progression $P\subset[L]$ of length at least $\lambda L$
by $h-k$ and intersecting with $[L]$ loses at most $\delta L+1$
terms. The intersection is a progression of length at least
$\lambda L/2$. Thus the mean of $g_i$ on $P$ is at least
$1/2-u/4$ if $\delta$ was small enough. The cap implies that
$B_i=\{n\in[L]:g_i(n)\ge\tau\}$ has density at least $1/2-u$
there. The proposition gives $g_1*g_2\ge s_0 L$ at $(2-5u)L$
sums in $[2,2L]$; values of $g_i$ off $[L]$ are nonnegative.
For $d_i=f_i-g_i$ and $v=f_j$ or $g_j$, H\"older gives
\[
 \int|\widehat{d_i}\widehat v|^2
 \le\|\widehat{d_i}\|_\infty\|\widehat{d_i}\|_3\|\widehat v\|_3^2
 \ll_{C_0}\delta L^3 .
\]
Expanding the convolution difference and using Parseval and
Chebyshev costs at most $uL$ sums at error threshold $s_0L/2$
if $\delta$ was sufficiently small. Take $c_0=s_0/2$.
\end{proof}

\section{The prime input and the order of limits}
Suppose the quantile assertion fails for one $A,l,m,r_0,\eta$.
For each positive integer $j$ there are arbitrarily large $X$
at which a fraction at least $\eta$ of the eligible even totals
have $R_A(N;l)\le X/(j\log^2 X)$. Put $\rho=1/(2b)$.
At stage $s$ first fix $w_s\ge s$ tending to infinity and
\[
 W=W_s=\operatorname{lcm}\bigl(m,\prod_{p\le w_s}p\bigr).
\]
Fix the moduli $q\le s$, a finite rational grid of prefixes and a
finite increasing list of rational input intervals in $[0,2]$,
eventually exhausting a dense grid and all rational intervals.
Fix $j_s\ge sW_s$. Choose one of the bad scales $X=X_s$ at
threshold $1/j_s$ beyond all the fixed-stage PNT, class-density
and Fourier thresholds explained below, with $K=\lfloor X/W\rfloor$
arbitrarily large. All choices of input units and fixed-stage
tests are finite when $X$ is chosen. Now choose an even class
$r\bmod W$ with $r\equiv r_0\pmod m$ with bad fraction at least $\eta-o(1)$, and
two unit residues $c_1,c_2$ with sum $r\bmod W$. Such units exist:
at each odd prime divisor choose $c_1$ outside $\{0,r\}$, at 2
choose it odd, and lift by the Chinese remainder theorem.
Use representatives $1\le c_i\le W$.

Write $p=Wn+c_i$, $y=p/X$, and on $0\le y\le2$ put
\[
 \nu_i(n)=\frac{\varphi(W)}{W}\log(p)\ind_{\PP}(p),\qquad
 f_i(n)=\nu_i(n)\ind_A(p).
\]
The weights vanish for $p\le1$. The marked two-fold convolution on
this particular unit pair restricted to the desired window, divided
by $K$, is at most $(1+o(1))\varphi(W)^2/(Wj_s)=o(1)$ at each
selected bad total, since every summand is nonnegative. The position
of a total is $x=N/X$, and its integer sum coordinate is
$(N-c_1-c_2)/W$. Rounding endpoints in these scaled coordinates
costs $O(1/K)$ in position at fixed stage.

We spell out the analytic estimates used in choosing $X$.
For each fixed $W$ and fixed interval $J\subset[0,2]$ of positive
length, indicate membership by $y\in J$. Uniformly in the unit
choices at that fixed $W$,
\begin{align}
 K^{-1}\|\widehat{(\nu_i-1)\ind_J}\|_\infty
       &\ll 1/(w_s-1)+o_{W,J}(1),\label{fourier}\\
 \|\widehat{f_i\ind_J}\|_3+\|\widehat{\nu_i\ind_J}\|_3+
       \|\widehat{\ind_J}\|_3&\ll K^{2/3}. \label{restriction}
\end{align}
The implied restriction constant is absolute. For
\eqref{restriction}, apply the one-linear-form restriction estimate
of Green and Tao \cite[Theorem 1.1 and Section 4]{gt} on
$[1,2K+O(1)]$ to $Wn+c_i$, with coefficients zero off the relevant
subset of primes. The singular series of this form is $W/\varphi(W)$;
the normalization above cancels it. One can use the logarithmic
prime weights since they are bounded by $\log(2X)$ and $W$ is fixed
before taking $X$ large. Translating an interval only changes the
phase of its transform. The possible initial term $n=0$ is negligible
at fixed $W$.

For \eqref{fourier}, use the usual prime major arcs of denominators
$q\le(\log X)^B$ and widths $(\log X)^B/K$ in the $n$ variable,
with a sufficiently large fixed $B$. On the arc at $a/q+\theta$,
Siegel--Walfisz and partial summation give the interval sum at $\theta$
times a rational coefficient. For $(q,W)=1$ its absolute value is
$|\mu(q)|/\varphi(q)$, by the Ramanujan sum after the linear change
of residue. For $(q,W)>1$ a shared prime leaves its $n$-coordinate
unrestricted, and the primitive additive character sums to zero on
that coordinate. At $q=1$ the main term is the transform of the
interval indicator. Other nonzero coefficients have size at most
$1/(w_s-1)$; the interval transform at the original nonprincipal
frequency is $o_W(K)$. Off the arcs, Vaughan's prime exponential-sum
estimate \cite[Ch.~3]{v} gives $o_W(K)$, uniformly on each fixed
interval. Indeed additive orthogonality removes the fixed progression
condition in the prime variable, changing approximating rational
denominators by at most a factor of $W$. One may use a smaller fixed
logarithmic exponent for the prime minor-arc estimate than in the
excluded $n$-arcs. Subtract prefix estimates for a general interval.
Thus after fixing $W_s$ one can make all remainders in
\eqref{fourier} at most $1/s$. Along the diagonal the normalized
Fourier error tends to zero.

For each fixed $q$ all its prime divisors eventually divide $W$.
Every class $c_i+Wa\bmod Wq$ is then reduced, with
$\varphi(Wq)=q\varphi(W)$. At fixed stage, the class PNT and the
liminf hypothesis give the weighted lower prefix bounds in these
classes at each grid point to error at most $1/s$ on the scaled
measure. For a positive endpoint $t$, one can discard primes below
$X/\log^2 X$ when lower-bounding the log weight and use
$\log p=(1+o(1))\log X$ on the rest. Zero endpoints are harmless.
This justifies taking all these thresholds before choosing the bad
scale.

\section{Limit profiles and reflections}
Extract a subsequence on which the measures
$K^{-1}\sum_n f_i(n)\delta_{(Wn+c_i)/X}$ converge weakly to
$F_i(y)\,dy$ on $[0,2]$. Their uncoloured majorants converge to
Lebesgue measure by the class PNT, so $0\le F_i\le1$.
Do the same simultaneously for weights $q f_i/K$ on each fixed
$n\equiv a\bmod q$, obtaining densities $F_{i,q,a}$ with
\[
 0\le F_{i,q,a}\le1,\qquad q^{-1}\sum_a F_{i,q,a}=F_i,\qquad
 \int_0^t F_{i,q,a}(y)\,dy\ge\rho t \quad(0\le t\le2).                \tag{3}
\]
The prefix inequalities extend from the grid by continuity.
Normalize the counting measure of the bad totals in the selected
class by $1/K$. Its limit is $e(x)\,dx$ on $[1,2]$, with
$0\le e\le1$ and $\int e>0$.

For almost every $x$ with $e(x)>0$ we claim
\[
               F_1(y)+F_2(x-y)\le1\quad\hbox{a.e. on }(lx,bx).       \tag{4}
\]
To prove this choose rational intervals $I,J$ of input positions
and a rational target interval $D\subset(1,2)$ with
$I,J\subset(lt,bt)$ for all $t\in D$. On these boxes the marked
convolution dominates
$f_1*\nu_2+\nu_1*f_2-\nu_1*\nu_2$, with each arm so restricted.
An uncoloured arm can be replaced by its interval indicator: by
\eqref{fourier}--\eqref{restriction} and the four-factor H\"older bound
in Lemma~\ref{transfer}, the squared error summed over all integer
sums is $o(K^3)$. For two uncoloured arms replace them in succession.
The remaining comparison, divided by $K$, converges uniformly in
the target position $t$ to
\[
          \int_{I\cap(t-J)}[F_1(y)+F_2(t-y)-1]\,dy .
\]
Indeed the cumulative measures converge uniformly because their weak
limits have continuous distribution functions. The integral is
continuous in $t$. On chosen bad totals the marked count is $o(K)$,
and the normalized Fourier errors tend to zero in measure. It follows
that the integral is nonpositive for $e(x)\,dx$-almost every $x\in D$.
Intersect over the countably many intervals and apply differentiation
at interior Lebesgue points of both densities to obtain (4).

On the resulting positive-measure set $E=\{e>0\}$, discarding a
null set once, integrate (4). By (3) and the unit caps,
\[
 (b-l)x\ \ge\ \sum_i\int_{lx}^{bx}F_i(y)\,dy
     \ \ge\ 2(\rho b-l)x=(b-l)x .                                    \tag{5}
\]
Thus each prefix through $bx$ has mass exactly $\rho bx$, each $F_i$
is one a.e. on $(0,lx)$, and equality holds a.e. in (4).

If $l>0$, the absolutely continuous function
$H(t)=\int_0^t F_2(y)\,dy-\rho t$ vanishes on $bE$.
At almost every point of that level set it has derivative zero.
Choose $x\in E$ with $H'(bx)=0$ and some $x'>x$ in $E$.
Since $F_1=1$ on $(0,lx')$, it is one throughout
$(lx,\min(lx',bx))$ up to a null set. Reflection at $x$ gives
$F_2=0$ immediately to the left of $bx$. This forces the left
derivative of $H$ at $bx$ to be $-\rho$, a contradiction.

It remains to consider $l=0$. Now $\rho=1/2$. Choose a density
point $x_0\in E$. For $x\in E$ we have
$F_1(y)+F_2(x-y)=1$ a.e. on $(0,x)$ and $\int_0^xF_i=x/2$.
Fix a compact interval $I_0\subset(0,x_0)$, with a small margin on
both sides. Composing the reflections at any two points $x,x'$
of $E$ sufficiently near $x_0$ gives
$F_2(z)=F_2(z+x'-x)$ for almost every $z\in I_0$. The set of such
points has positive measure. Its difference set contains a
neighbourhood of zero by Steinhaus's theorem (equivalently by
continuity at zero of the autocorrelation of its indicator).
Convolving on slightly smaller intervals with a smooth approximate
identity yields locally constant smoothings. Taking their limit in
$L^1$ and exhausting $(0,x_0)$ proves constancy there. The identity
at $x_0$ also gives constancy of $F_1$. Their prefix masses show
that both constants are one half.

For every $q$, (3) now gives $\int_0^tF_{i,q,a}=t/2$ for every
$a\bmod q$ and $0\le t\le x_0$: the average equals the common lower
bound. Choose a fixed rational interval $D$ around $x_0$ with
$\int_D e>0$ and $D/2\subset(0,x_0)$. In the two input coordinates
take the corresponding intervals of primes with $p/X\in D/2$.
Trim $O(1)$ integer positions to obtain intervals of the same
length $L=(|D|/2+o(1))K$. After translation their sum interval
differs from $D$ by $O(1/K)$ at the endpoints in physical units.
On both inputs every progression of length at least
$\lambda L/2$ has mean $1/2+o(1)$ for each fixed $\lambda>0$.
Only bounded steps occur, and uniformity in the endpoints follows
by subtracting cumulative measures in each fixed residue class.

Fix $u<\min(1/16,\int_D e/(4|D|))$. The restriction constant
in units of $L^{2/3}$ is now $O((2/|D|)^{2/3})$, fixed before
selecting the constants in Lemma~\ref{transfer}. Equation
\eqref{fourier} in these length units has error tending to zero.
Thus on all but at most $3u+o(1)$ of the totals of $D$ as a
proportion, the marked convolution exceeds $c_0L$. The bad fraction
in $D$ tends to $\int_D e/|D|>3u$ and its counts are $o(K)$.
This contradiction proves the quantile assertion. Allowing $\eta$
to decrease and covering an initial segment by dyads gives the
almost-everywhere representability conclusion.

\section{Sharpness}
The following construction adapts Alsetri--Shao \cite[Remark 1.3]{as}. At $l=0$ the blocks coincide.
Fix $\rho<1/(2b)$, $\rho>0$, and take $T_j$ growing sufficiently
rapidly, for example $T_{j+1}\ge T_j^2$ with disjoint intervals
$(\rho bT_j,bT_j]$. Remove all primes in these intervals and retain
the others. In every fixed reduced class, the PNT shows that the
minimum relative prefix density on the $j$th block occurs at its
right endpoint up to $o(1)$ and equals $\rho+o(1)$. Between blocks
the relative density increases. For $2\rho bT_j<N<T_j$, any
retained prime in the window must be at most $\rho bT_j$.
Two such primes cannot sum to $N$. This interval contains a positive
fraction of the even integers of $[T_j/2,T_j]$, also after restriction
to any fixed progression containing even integers. This proves sharpness.
At $l=0$ the platform has also accepted, on 1 December 2026, a Lean
proof of a stronger construction: for each $\alpha\in(0,1/2]$ and any
prescribed $\rho(N)\to0$, a set with local density exactly $\alpha$ in
every reduced class whose sumset misses at least $(1/2-\alpha+\rho(N))N$
even integers in every large interval $(N,2N]$ \cite{grs}.

\end{document}